\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\hypersetup{pdftitle={Log-Sobolev inequality for two-dimensional lattice gauge theories at all couplings, including U(1) and U(N)},pdfauthor={Yan Ru Pei},pdfkeywords={lattice gauge theory, log-Sobolev inequality, approximate tensorization, Yang-Mills, U(1), compact Lie group}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\g}{\mathfrak g}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\mub}{\bar\mu}
\newcommand{\xb}{\bar x}
\newcommand{\Cb}{\bar C}
\newcommand{\cE}{\mathcal E}
\newcommand{\cJ}{\mathcal J}

\title{Log-Sobolev inequality for two-dimensional lattice gauge theories\\ at all couplings, including $\mathrm U(1)$ and $\mathrm U(N)$}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24122261}{doi:10.5281/zenodo.24122261}}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a compact connected Lie group with a bi-invariant metric, and let $w$ be a strictly positive $C^1$
class function on $G$. Examples are the Wilson weight at every real coupling $\beta$, the Villain weight and the
heat kernel. We prove that the lattice gauge measure with plaquette weight $w$ on the torus $(\Z/L\Z)^2$ satisfies a
log-Sobolev inequality for the gradient (Langevin) Dirichlet form, with a constant that depends on $G$, the metric
and $w$ but not on $L$. Piazza and Shen proved this for $\mathrm{SU}(N)$ with the Wilson weight, and remark that
their strategy also gives $\mathrm{SO}(N)$, $N\ge3$. Their argument needs the Ricci curvature of $G$ to be uniformly
positive, and they note in their Remark~1.2 that for this reason it does not extend to $\mathrm U(1)$ without further
ideas. The same obstruction affects $\mathrm U(N)$ and every group whose Lie algebra has a nontrivial centre. We keep
their two-scale decomposition and replace the curvature step for the coarse-grained
measure by approximate tensorization of entropy in the sense of Caputo, Menz and Tetali. That criterion needs only
sup-norm bounds on ratios of conditional densities, which Doeblin's argument supplies for every compact group. We
write out the Caputo--Menz--Tetali theorem for bounded densities on arbitrary product probability spaces. The
constant we obtain grows very fast with the coupling. By Piazza and Shen's example, some growth in $\beta$ cannot
be avoided in this generality.
\end{abstract}

\noindent{\small\textbf{Keywords:} lattice gauge theory; log-Sobolev inequality; approximate tensorization of
entropy; Yang--Mills measure; compact Lie group.}

\section{Introduction}\label{sec:intro}

\subsection{Setting and main result}\label{ssec:setting}

Let $G$ be a compact connected Lie group with Lie algebra $\g$. Fix an $\Ad$-invariant inner product
$\langle\cdot,\cdot\rangle$ on $\g$; one exists by averaging over $G$. Extend it to a bi-invariant Riemannian metric on
$G$, and write $D_G<\infty$ for the diameter of $G$ in this metric. The Haar probability measure $\dd U$ equals the
normalized Riemannian volume, because the Riemannian volume is left-invariant. For $F\in C^1(G)$, define
$\nabla F(U)\in\g$ by
\[
  \langle \nabla F(U),X\rangle=\frac{\dd}{\dd t}F(Ue^{tX})\Big|_{t=0},\qquad X\in\g .
\]
Left translations are isometries, so $|\nabla F(U)|$ is the norm of the Riemannian gradient.

Let $\Lambda_L=(\Z/L\Z)^2$. Write $E_L$ for its positively oriented edges ($|E_L|=2L^2$) and $P_L$ for its positively
oriented plaquettes ($|P_L|=L^2$). A configuration is $U=(U_e)_{e\in E_L}\in G^{E_L}$, with $U_{e^{-1}}=U_e^{-1}$. For
$p\in P_L$, $U_p$ is the ordered product of the edge variables around $p$, read counterclockwise from a corner. For
$F\in C^1(G^{E_L})$, $\nabla_eF$ is the gradient in the variable $U_e$.

The plaquette weight $w:G\to(0,\infty)$ is a $C^1$ \emph{class function}, that is $w(gUg^{-1})=w(U)$. Then $w(U_p)$
does not depend on the starting corner of $p$. Multiplying $w$ by a constant does not change the measure below, so we
normalize $\int_G w\,\dd U=1$. Set
\[
  w_-:=\min_G w\in(0,1],\qquad O_w:=\osc\log w=\max\log w-\min\log w,\qquad g_w:=\|\nabla\log w\|_\infty .
\]
The lattice gauge measure is
\begin{equation}\label{eq:muL}
  \mu_L(\dd U)=\frac1{Z_L}\prod_{p\in P_L}w(U_p)\prod_{e\in E_L}\dd U_e .
\end{equation}

\paragraph{Examples.}
The following weights are smooth, strictly positive class functions, so Theorem~\ref{thm:main} applies to each.
\begin{itemize}
\item The Wilson weight $w\propto\exp(\beta\,\mathrm{Re}\,\chi_\tau(U))$ for any finite-dimensional unitary
  representation $\tau$ of $G$, with character $\chi_\tau$, and \emph{any} $\beta\in\R$. This includes
  $e^{\beta\cos\theta}$ on $\mathrm U(1)$, $e^{N\beta\,\mathrm{Re}\,\mathrm{Tr}\,U}$ on $\mathrm U(N)$ and
  $\mathrm{SU}(N)$, and the corresponding weights on $\mathrm{SO}(N)$ and $\mathrm{Sp}(N)$.
\item The Villain weight $\sum_{k\in\Z}e^{-\beta(\theta-2\pi k)^2/2}$ on $\mathrm U(1)$.
\item The heat kernel of $G$ at any positive time.
\end{itemize}

For a probability measure $\nu$ and a measurable $f\ge0$, write $\Ent_\nu(f):=\nu(f\log f)-\nu(f)\log\nu(f)$.

\begin{theorem}\label{thm:main}
Let $G$, $\langle\cdot,\cdot\rangle$ and $w$ be as above. There is a constant $C=C(G,\langle\cdot,\cdot\rangle,w)<\infty$,
given explicitly in~\eqref{eq:C}, such that for every $L\ge1$ and every $F\in C^1(G^{E_L})$,
\begin{equation}\label{eq:LSI}
  \Ent_{\mu_L}(F^2)\le 2C\sum_{e\in E_L}\int|\nabla_eF|^2\,\dd\mu_L .
\end{equation}
\end{theorem}

Here $C$ depends only on $G$, $\langle\cdot,\cdot\rangle$ and $w$; in particular it does not depend on $L$.

For $G=\mathrm{SU}(N)$ and $w\propto e^{N\beta\,\mathrm{Re}\,\mathrm{Tr}\,U}$, Theorem~\ref{thm:main} is Piazza and
Shen's Theorem~1.1~\cite{PS}, with a different constant; they remark that their proof strategy also works for
$\mathrm{SO}(N)$, $N\ge3$ \cite[Remark~1.2]{PS}. The groups that the curvature argument cannot reach are those whose
Lie algebra has a nontrivial centre: $\mathrm U(1)=\mathrm{SO}(2)$, $\mathrm U(N)$, tori, and products such as
$\mathrm U(1)\times\mathrm{SU}(2)$. For other semisimple groups, for example $\mathrm{Sp}(N)$, \cite{PS} state no
result, although their curvature step applies; Theorem~\ref{thm:main} covers them too. It also allows arbitrary
strictly positive $C^1$ class-function weights.

As usual, \eqref{eq:LSI} implies a Poincar\'e inequality with the same constant (Lemma~\ref{lem:tools}(iii)). It also
implies exponential decay of relative entropy, at a rate independent of $L$, for the Langevin dynamics reversible with
respect to $\mu_L$; see e.g.~\cite{BGL14,GZ03}.

\paragraph{The constant.}
The constant in Theorem~\ref{thm:main} is the following. All quantities below depend only on $G$,
$\langle\cdot,\cdot\rangle$ and $w$. Let
\[
  C_G:=\frac{(1+2\pi)D_G^2}{\pi^2},
\]
a log-Sobolev constant for Haar measure (Lemma~\ref{lem:haar}). Assume $w\not\equiv1$ (and put $C:=C_G$ if
$w\equiv1$), so that $w_-<1$. For integers $m\ge1$ define
\begin{equation}\label{eq:eps}
  \varepsilon_m:=(1-w_-)^{m^2-1}\|w-1\|_\infty,\qquad o_m:=\log\frac{1+\varepsilon_m}{1-\varepsilon_m}\ \
  (\text{when }\varepsilon_m<1),
\end{equation}
\begin{equation}\label{eq:Gamma}
  \Gamma(m):=16m\big(e^{8o_m}-1\big)+8m\big(e^{4o_m}-1\big)e^{8o_m}.
\end{equation}
Since $1-w_-<1$, $\varepsilon_m$ tends to $0$ faster than exponentially in $m$. Also $o_m\le3\varepsilon_m$ once
$\varepsilon_m\le\frac12$. Hence $\Gamma(m)\to0$ at the rate $m\varepsilon_m$. Let $m=m(G,w)$ be the least integer
$m\ge1$ with $\varepsilon_m<1$ and $\Gamma(m)\le\frac12$, and set $o:=o_m$. Finally let
\begin{equation}\label{eq:C}
  K_0:=e^{4m^2O_w}C_G,\qquad \Cb:=2e^{2o}C_G,\qquad
  C:=\max\big\{2\Cb,\;K_0\big(1+128\,m^2\,\Cb\,g_w^2\big)\big\}.
\end{equation}

\subsection{Why curvature was needed, and why it fails for \texorpdfstring{$\mathrm U(1)$}{U(1)} and
\texorpdfstring{$\mathrm U(N)$}{U(N)}}\label{ssec:curvature}

Shen, Zhu and Zhu~\cite[Theorem~1.4]{SZZ23} proved log-Sobolev and Poincar\'e inequalities for lattice Yang--Mills
measures in every dimension at strong coupling, for $\mathrm{SO}(N)$ and $\mathrm{SU}(N)$, via the Bakry--\'Emery
criterion~\cite{BE85}. Piazza and Shen~\cite{PS} reached all couplings in two dimensions with a two-scale argument
in the spirit of \cite{OR07,GOVW09}:
\begin{enumerate}
\item Divide $\Lambda_L$ into blocks of side about $m$.
\item Integrate out, in each block, the edges crossed by a spanning tree of its plaquettes. In two dimensions this
  produces, for each block, the $n$-fold convolution $w^{*n}$ evaluated at the holonomy around the block boundary.
\item The convolutions $w^{*n}$ tend to $1$ as $n\to\infty$ (a Doeblin argument, \cite[Lemma~2.1]{PS}). The
  Hessians of $\log w^{*n}$ tend to $0$ as well \cite[Lemma~2.2 and (2.5)]{PS}.
\item The coarse measure on the block boundaries therefore has a potential with Hessian at most $\frac12$ in operator
  norm \cite[Lemma~4.1 and p.~7]{PS}. Since $\Ric_{\mathrm{SU}(N)}=\frac N2\langle\cdot,\cdot\rangle$ for the
  normalization of the inner product in \cite{PS}, the Bakry--\'Emery criterion gives the coarse measure an LSI
  \cite[(4.3)]{PS}.
\item The block interiors are handled by Holley--Stroock, and the two scales are glued by the entropy chain rule and
  a gradient estimate \cite[\S\S5--6]{PS}.
\end{enumerate}

Step~4 needs $\Ric_G\ge c\,\langle\cdot,\cdot\rangle$ for some $c>0$. For a bi-invariant metric and an orthonormal
basis $(E_j)$ of $\g$, Lemma~\ref{lem:haar} gives
\begin{equation}\label{eq:Ric}
  \Ric(X,X)=\tfrac14\sum_j|[X,E_j]|^2 .
\end{equation}
For $\mathrm U(1)$, $\Ric\equiv0$. For $\mathrm U(N)$, $\Ric$ vanishes in the central direction $i\R\cdot I$. Piazza
and Shen record the obstacle in \cite[Remark~1.2]{PS}: because the argument relies on uniformly positive Ricci
curvature, it ``does not extend to $G=\mathrm U(1)$ \ldots\ without further ideas''.

\begin{remark}[curvature of non-semisimple groups]\label{rem:semisimple}
By~\eqref{eq:Ric}, $\Ric(X,X)=0$ exactly when $X$ lies in the centre $\mathfrak z(\g)$ of $\g$, so $\Ric_G$ is
uniformly positive if and only if $G$ is semisimple (standard; see \cite{Mil76}). When $\mathfrak z(\g)\ne0$, the
Bakry--\'Emery condition fails for the coarse measure $\mub\propto e^{\bar H}$ on the block-boundary edges (defined
in Lemma~\ref{lem:disint}), however small $\bar H$ is. Indeed, move one block-boundary edge variable $s_e$ along the
closed geodesic $t\mapsto s_ee^{tZ}$, where $0\ne Z\in\mathfrak z(\g)$ and $e^{TZ}=1$ for some $T>0$; such $Z$ exist
because the identity component of the centre of $G$ is a torus. The condition would ask for
$-\frac{\dd^2}{\dd t^2}\bar H\ge c|Z|^2>0$ along this closed curve, and no smooth periodic function satisfies this.
None of this is used below: the proofs use only $\Ric\ge0$.
\end{remark}

\subsection{Strategy}\label{ssec:strategy}

We keep Piazza and Shen's decomposition and change one step. Of the curvature inputs, we keep only the fact that a
bi-invariant metric has $\Ric\ge0$, which holds for every compact $G$ by~\eqref{eq:Ric}.

\begin{enumerate}
\item \textbf{Coarse measure (replaces \cite[\S4]{PS}).} We do not use the Hessian of the coarse potential. We use
  approximate tensorization of entropy~\cite{CMT}: entropy under the coarse measure is bounded by a constant times the
  sum of single-edge conditional entropies. The Caputo--Menz--Tetali criterion asks only that the conditional density
  of each edge changes little, \emph{in sup-norm ratio}, when another edge is changed. Doeblin's bound
  $\|w^{*n}-1\|_\infty\le(1-w_-)^{n-1}\|w-1\|_\infty$ (Lemma~\ref{lem:doeblin}) gives exactly this, for every compact
  $G$ and every $\beta$, once the blocks are large. Theorem~\ref{thm:AT} in \S\ref{ssec:AT} states the criterion in
  the form we use.
\item \textbf{Single edges.} The single-edge conditional laws of the coarse measure are Haar measure on $G$ perturbed
  by a potential of oscillation at most $2o$. They satisfy an LSI by the Haar LSI on $G$ and the Holley--Stroock
  lemma. The Haar LSI with constant $C_G$ holds on every compact connected $G$: $\Ric\ge0$ and $D_G<\infty$, so
  Wang's lower bound on the log-Sobolev constant~\cite{Wan97} applies, in the form of \cite[Theorem~7.3]{Led99}.
\item \textbf{Fine scale and gluing.} The remaining steps of~\cite{PS} use no curvature: the Holley--Stroock bound for
  the block interiors \cite[(5.3)--(5.5)]{PS}, the chain rule \cite[(6.1)]{PS}, and the gradient estimate
  \cite[Lemma~6.1]{PS}. We redo them for general $G$ with $O_w$ and $g_w$ in place of the $\mathrm{SU}(N)$ bounds.
\end{enumerate}

Piazza and Shen's Hessian estimates \cite[Lemma~2.2, (2.5), Lemma~4.1]{PS} are not needed.

\subsection{Approximate tensorization on product spaces}\label{ssec:AT}

\begin{theorem}[approximate tensorization on product probability spaces; continuum form of
{\cite[Theorem~2.1]{CMT}}]\label{thm:AT}
Let $(\Omega_k,\mathcal F_k,\lambda_k)$, $k=1,\dots,N$, be probability spaces, and let $\lambda=\bigotimes_k\lambda_k$.
Let $\mu=\rho\lambda$, where $\rho$ is measurable, $\int\rho\,\dd\lambda=1$, and $c_-\le\rho\le c_+$ everywhere for
constants $0<c_-\le c_+<\infty$. Write $x=(x_k,\xb_k)$, with $\xb_k$ the coordinates other than $k$. Define, at every
point,
\[
  \hat\rho_k(\xb_k):=\int\rho(z,\xb_k)\,\lambda_k(\dd z),\qquad
  \pi_k(z\mid\xb_k):=\frac{\rho(z,\xb_k)}{\hat\rho_k(\xb_k)},
\]
\[
  \mu_k[f](x):=\int f(z,\xb_k)\,\pi_k(z\mid\xb_k)\,\lambda_k(\dd z).
\]
For $i\ne k$, write $\xb_{ik}$ for the coordinates other than $i,k$, and let
\[
  \varphi_{ik}(x_i,y_i,x_k,\xb_{ik}):=\frac{\pi_k(x_k\mid x_i,\xb_{ik})}{\pi_k(x_k\mid y_i,\xb_{ik})},\qquad
  \alpha_{ik}:=\sup\varphi_{ik},
\]
\[
  \delta_{ik}:=\sup\big|\varphi_{ik}(x_i,y_i,x_k,\xb_{ik})-\varphi_{ik}(x_i,y_i,y_k,\xb_{ik})\big|,
\]
with both suprema over all arguments. Let
\[
  \gamma:=\max_i\sum_{k\ne i}\big(\alpha_{ik}\alpha_{ki}-1\big),\qquad
  \kappa:=\frac14\max_i\sum_{k\ne i}\big(\delta_{ik}+\delta_{ki}\big)\alpha_{ik}\alpha_{ki}.
\]
If $\gamma+\kappa<1$, then for every bounded measurable $f\ge0$,
\begin{equation}\label{eq:AT}
  \Ent_\mu(f)\le\frac1{1-\gamma-\kappa}\sum_{k=1}^N\mu\big[\Ent_{\mu_k}(f)\big],
\end{equation}
where $\Ent_{\mu_k}(f)=\mu_k[f\log f]-\mu_k[f]\log\mu_k[f]$.
\end{theorem}

Theorem~\ref{thm:AT} is Caputo, Menz and Tetali's Theorem~2.1~\cite{CMT}, with the same $\gamma$ and $\kappa$. They
state it for countable $\Omega_k$, assuming the ergodicity condition~\cite[(2.3)]{CMT}. They also remark
\cite[p.~3]{CMT} that there is ``no difficulty in transferring the same proof'' to $\Omega=\R^N$. We follow their
proof in Section~\ref{sec:AT}, with two differences.
\begin{itemize}
\item Ergodicity follows from the bounds $c_\pm$, as in \cite[Lemma~2.2]{CMT}.
\item Their proof bounds sums by a supremum of $\pi_i(y_i\mid z,\cdot)$ over $z\in\Omega_k$, in the main
  cancellation (before \cite[(3.16)]{CMT}) and in the covariance term (\cite[(3.18)--(3.20)]{CMT}). In the continuum
  this is a supremum over an uncountable family. We replace both uses by a pointwise symmetrization,
  \eqref{eq:A2}, so no measurable selection is needed.
\end{itemize}
Marton~\cite[Theorem~1]{Mar13} proved an earlier, weighted approximate tensorization in the continuum, for
$\Omega=\R^N$ and $\mu=e^{-V}\dd x$, under Hessian-type weak-dependence conditions and a one-site LSI. The sup-norm
form of \cite{CMT} is the one that fits the coarse measure, which lives on a product of copies of $G$ and is
controlled only in sup norm. Other criteria for log-Sobolev inequalities of weakly dependent systems that avoid a
global Bakry--\'Emery bound include those of Zegarlinski~\cite{Zeg92} and of Stroock and Zegarlinski~\cite{SZ92},
formulated, as their titles indicate, in terms of Dobrushin's uniqueness condition and the Dobrushin--Shlosman mixing
condition. Another is the criterion of Otto and Reznikoff~\cite{OR07}, which uses one-site LSIs and bounds on mixed
second derivatives. We do not examine whether any of them applies to the coarse measure. In a different direction,
Chevyrev and Shen~\cite{CS26} prove that the continuum two-dimensional Yang--Mills measure on the torus is invariant
for the renormalized Langevin dynamic, for every compact connected structure group.

\subsection{Remarks on the constant and on the scope}\label{ssec:remarks}

\begin{remark}[the constant]\label{rem:constant}
The constant~\eqref{eq:C} is explicit but very large, and it is not uniform in the coupling.
\begin{itemize}
\item For the Wilson weight, $O_w$ grows linearly in $|\beta|$.
\item $m=m(G,w)\to\infty$ as $|\beta|\to\infty$, because $w_-\to0$.
\item $C\ge K_0=e^{4m^2O_w}C_G$.
\end{itemize}
For $\mathrm U(1)$ with $w\propto e^{\beta\cos\theta}$, the definition of $m$ gives $m=5,13,233$ at
$\beta=1,2,5$. Some growth in $\beta$ is unavoidable at this generality: for $\mathrm{SU}(N)$ with $4\mid N$, Piazza
and Shen show that the optimal constant is at least $c\beta^{1/3}$ \cite[\S7]{PS}. We make no claim about the
optimal growth. In our proof, the constant depends on the coupling through two steps: the choice of $m$, which needs
$(1-w_-)^{m^2}$ to be small, and Lemma~\ref{lem:cond}, which applies Holley--Stroock to a whole block.
\end{remark}

\begin{remark}[what is not covered, and where the method stops]\label{rem:scope}
The following lie outside what we prove.
\begin{itemize}
\item \emph{Heat-bath form.} We prove only the gradient (Langevin) form. Theorem~\ref{thm:AT} is applied to the
  coarse measure, not to $\mu_L$. The two-scale assembly differentiates in the coarse variables
  (Lemma~\ref{lem:grad}), so it is intrinsically a gradient argument. A log-Sobolev inequality or approximate
  tensorization for the single-edge Gibbs sampler of $\mu_L$ is not proved here.
\item \emph{Other geometries.} We work on tori. Boxes with boundary conditions, other surfaces and other planar
  lattices are not treated here.
\item \emph{Three and more dimensions.} There, integrating out block interiors no longer gives a function of the
  block's boundary holonomy; it produces ``nonlocal, larger Wilson loops'' \cite[p.~2]{PS}. The argument then gives
  no sup-norm control of the coarse measure, so Theorem~\ref{thm:AT} has no input. Our proof uses
  two-dimensionality chiefly in the convolution identity, Lemma~\ref{lem:conv} (with the block structure of
  Lemmas~\ref{lem:disint}--\ref{lem:geom}).
\item \emph{Disconnected groups.} A gradient LSI fails for disconnected $G$: the indicator of a component has zero
  gradient. Connectedness enters only through the Haar LSI (Lemma~\ref{lem:haar}), whose source assumes a connected
  manifold.
\item \emph{Weights.} Weights with zeros and weights that are not class functions are excluded.
\end{itemize}
\emph{Where the method stops.}
\begin{itemize}
\item \emph{Gauge structure.} For two-dimensional spin models such as the XY model, integrating out block interiors
  does not produce single-variable convolutions, and the argument has no analogue of Lemma~\ref{lem:doeblin}. What
  separates the gauge case is the combination of Lemmas~\ref{lem:doeblin} and~\ref{lem:conv}.
\item \emph{The tensorization criterion.} Theorem~\ref{thm:AT} needs $\gamma+\kappa<1$. For the Curie--Weiss model at
  $\beta\ge1$, approximate tensorization with a bounded constant fails \cite[p.~6]{CMT}; there
  $\gamma=\Theta(\beta)$, so the hypothesis fails as well.
\end{itemize}
\end{remark}

\begin{remark}[the torus constraint]\label{rem:torus}
On the torus the plaquette variables are not independent: a suitably ordered product of the plaquette holonomies,
each transported to a common base point, equals the commutator of the two noncontractible holonomies. The proof
never uses independence of plaquette variables. Theorem~\ref{thm:AT} is applied to the exact density of the coarse
measure.
\end{remark}

\paragraph{Organization.}
Section~\ref{sec:blocks} sets up the block decomposition for general $G$. Section~\ref{sec:proof} proves
Theorem~\ref{thm:main}, given Theorem~\ref{thm:AT}. Section~\ref{sec:AT} proves Theorem~\ref{thm:AT}.
Appendix~\ref{app:blocks} contains the proofs of the block lemmas, and Appendix~\ref{app:haar} contains the Haar
log-Sobolev inequality and the perturbation lemmas. Where each hypothesis enters is recorded in
Remarks~\ref{rem:constant} and~\ref{rem:scope}.

\section{Block decomposition for a general group}\label{sec:blocks}

This section adapts \cite[\S\S2--3]{PS} to general $G$ and $w$. Throughout, $L\ge2m$ and $w\not\equiv1$.

\paragraph{Convolution.}
For $f,h\in C(G)$ let $(f*h)(U):=\int_G f(V)h(V^{-1}U)\,\dd V$. Convolution is associative. If $h$ is a probability
density, then $\|f*h\|_\infty\le\|f\|_\infty$, and $1*h=h*1=1$; this uses unimodularity of $G$. A convolution of
class functions is a class function, because Haar measure is conjugation invariant. Write $w^{*n}$ for the $n$-fold
convolution of $w$.

\begin{lemma}[Doeblin; {\cite[Lemma~2.1]{PS}} for general $G$]\label{lem:doeblin}
Let $v:=(w-w_-)/(1-w_-)$, a probability density. For every $k\ge1$ (with $h*v^{*0}:=h$),
\[
  w^{*k}-1=(1-w_-)^{k-1}(w-1)*v^{*(k-1)},\qquad \|w^{*k}-1\|_\infty\le(1-w_-)^{k-1}\|w-1\|_\infty,\qquad
  w^{*k}\ge w_- .
\]
In particular, if $n\ge m^2$, then $1-\varepsilon_m\le w^{*n}\le1+\varepsilon_m$ and $\osc\log w^{*n}\le o_m$.
\end{lemma}

The splitting $w=w_-+(1-w_-)v$ is Doeblin's minorization~\cite{Doe38}. Piazza and Shen use it with an explicit
lower bound in place of $w_-$. The proof is in Appendix~\ref{app:blocks}.

\paragraph{Tiling.}
Following \cite[footnote~3]{PS}, write $L=qm+r$ with $q\ge2$ and $0\le r<m$. Partition $\Z/L\Z$ into $q$ consecutive
intervals of plaquette columns: $q-1$ of length $m$ and one of length $m+r\in[m,2m-1]$. Do the same for rows. The
\emph{blocks} are the products of a column interval and a row interval; write $\mathcal B$ for the set of blocks.
A block $B$ is an $a\times b$ rectangle of
plaquettes with $a,b\in[m,2m-1]$, and $n_B:=ab\in[m^2,(2m-1)^2]$. Each plaquette lies in exactly one block. The edges
of $B$ are the edges of its plaquettes; the \emph{perimeter} $\partial B$ consists of the $2(a+b)$ edges on the
boundary of the rectangle.

\paragraph{The axial tree.}
Number the columns of $B$ by $1,\dots,a$ and the rows by $1,\dots,b$, from the bottom. Let $T_B$ be the tree on the
plaquettes of $B$ that joins horizontally adjacent plaquettes of row~$1$, and vertically adjacent plaquettes in each
column (\cite[Fig.~1]{PS}; see Figure~\ref{fig:block}). It has $n_B-1$ edges. Let $I_B$ be the set of edges of $B$
separating two plaquettes adjacent in $T_B$:
\begin{itemize}
\item the $a-1$ vertical edges between consecutive plaquettes of row~1;
\item the $a(b-1)$ horizontal edges inside the columns.
\end{itemize}
So $|I_B|=n_B-1$. The remaining edges of $B$ are $S_B$. They are the perimeter $\partial B$ together with the
\emph{spikes}: $a-1$ vertical segments, one on each interior column line, each made of the $b-1$ edges above row~1.
So $|S_B|=2(a+b)+(a-1)(b-1)=(a+1)(b+1)$. Set $I:=\bigcup_BI_B$ and $S:=\bigcup_BS_B=E_L\setminus I$. Write
$U=(x,s)$ with $x\in G^I$ and $s\in G^S$. Let $W_{\partial B}(s)$ be the holonomy around $\partial B$, read
counterclockwise. Its conjugacy class does not depend on the starting corner.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.05]
  \foreach \c in {1,2,3}{
    \draw[red!70!black,dashed,thick] (\c,0)--(\c,1);
    \draw[blue!70!black,very thick] (\c,1)--(\c,3);
  }
  \foreach \y in {1,2}{
    \foreach \c in {0,1,2,3}{
      \draw[red!70!black,dashed,thick] (\c,\y)--(\c+1,\y);
    }
  }
  \draw[blue!70!black,very thick] (0,0) rectangle (4,3);
  \draw[gray,thin] (0.5,0.5)--(3.5,0.5);
  \foreach \c in {0,1,2,3}{
    \draw[gray,thin] (\c+0.5,0.5)--(\c+0.5,2.5);
    \foreach \y in {0,1,2}{ \fill[gray] (\c+0.5,\y+0.5) circle (1.6pt); }
  }
  \draw[blue!70!black,very thick] (4.4,2.4)--(5.0,2.4);
  \node[right] at (5.1,2.4) {\small $S_B$: perimeter and spikes (solid)};
  \draw[red!70!black,dashed,thick] (4.4,1.6)--(5.0,1.6);
  \node[right] at (5.1,1.6) {\small $I_B$: edges crossed by $T_B$ (dashed)};
  \draw[gray,thin] (4.4,0.8)--(5.0,0.8);
  \fill[gray] (4.4,0.8) circle (1.6pt);
  \fill[gray] (5.0,0.8) circle (1.6pt);
  \node[right] at (5.1,0.8) {\small $T_B$: axial tree (grey)};
\end{tikzpicture}
\caption{A block with $a=4$ and $b=3$. Integrating the dashed edges leaves a function of the boundary holonomy
(Lemma~\ref{lem:conv}). The three spikes cancel from the boundary word.}
\label{fig:block}
\end{figure}

\begin{lemma}[convolution identity; {\cite[(3.1)]{PS}} for general $G$]\label{lem:conv}
For every block $B$ and every $s$,
\[
  \int_{G^{I_B}}\prod_{p\subset B}w(U_p)\prod_{e\in I_B}\dd U_e=w^{*n_B}\big(W_{\partial B}(s)\big).
\]
In particular, the left side depends on $s$ only through the perimeter edges.
\end{lemma}

The proof (Appendix~\ref{app:blocks}) integrates the edges of $I_B$ one at a time. Each integration merges two
regions, and their weights convolve. This step uses that $w$ is a class function and that the lattice is
two-dimensional.

\begin{lemma}[disintegration; {\cite[(3.2)--(3.3)]{PS}}]\label{lem:disint}
$\mu_L(\dd s,\dd x)=\mub(\dd s)\,\nu_s(\dd x)$, where
\[
  \mub(\dd s)=\frac1{\bar Z}\prod_Bw^{*n_B}\big(W_{\partial B}(s)\big)\prod_{e\in S}\dd s_e,\qquad
  \nu_s=\bigotimes_B\nu_{B,s},\qquad
  \nu_{B,s}(\dd x_B)=\frac{\prod_{p\subset B}w(U_p)}{w^{*n_B}(W_{\partial B}(s))}\prod_{e\in I_B}\dd x_e .
\]
Under $\mub$ the spike edges are independent, Haar distributed, and independent of the perimeter edges.
\end{lemma}

\begin{proof}
Each plaquette lies in exactly one block, and an edge of $I_B$ belongs only to plaquettes of $B$. So the density
of~\eqref{eq:muL} factorizes over blocks in the $x$ variables. Apply Lemma~\ref{lem:conv} to each block. The spikes
do not appear in the density of $\mub$.
\end{proof}

\begin{lemma}[geometry; uniform in $L$]\label{lem:geom}
Let $L\ge2m$.
\begin{enumerate}
\item[(i)] Each block is an embedded rectangle. Each perimeter edge lies on the perimeters of exactly two distinct
  blocks, and is an edge of no other block.
\item[(ii)] For every edge $e$, the plaquettes containing $e$ lie in a set $R(e)$ of at most two blocks. If $e\in I_B$
  or $e$ is a spike of $B$, then $R(e)=\{B\}$.
\item[(iii)] A perimeter edge shares a perimeter with fewer than $16m$ other edges, and with each of them it shares at
  most two perimeters.
\item[(iv)] For every block $B$, $\#\{e\in S:B\in R(e)\}=|S_B|=(a+1)(b+1)\le4m^2$.
\end{enumerate}
\end{lemma}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection{Tools}

\begin{lemma}\label{lem:tools}
\begin{enumerate}
\item[(i)] \textup{(Haar LSI.)} For every finite set $A$ and every $f\in C^1(G^A)$,
  \[\Ent_{\dd U^{\otimes A}}(f^2)\le2C_G\int\sum_{a\in A}|\nabla_af|^2\,\dd U^{\otimes A}.\]
\item[(ii)] \textup{(Holley--Stroock.)} Let $\nu$ be a probability measure on a manifold with
  $\Ent_\nu(f^2)\le2K\int|\nabla f|^2\dd\nu$ for all $f\in C^1$. Let $\tilde\nu=Z^{-1}e^V\nu$ with $V$ bounded. Then
  $\Ent_{\tilde\nu}(f^2)\le2e^{\osc V}K\int|\nabla f|^2\dd\tilde\nu$.
\item[(iii)] \textup{(LSI $\Rightarrow$ Poincar\'e.)} Under the hypothesis of (ii),
  $\Var_\nu(f)\le K\int|\nabla f|^2\dd\nu$.
\item[(iv)] \textup{(Tensorization.)} If $\nu_1,\dots,\nu_r$ satisfy the inequality in (ii) with constant $K$, on
  manifolds $M_1,\dots,M_r$, then so does $\bigotimes_j\nu_j$ on $\prod_jM_j$, with $|\nabla f|^2=\sum_j|\nabla_jf|^2$.
\end{enumerate}
\end{lemma}

Part (i) is \cite[Theorem~7.3]{Led99} applied to $G$, which is compact and connected with $\Ric\ge0$ by
\eqref{eq:Ric}. Parts (ii)--(iv) are standard \cite{HS87}, \cite[pp.~144, 200]{Led99}. Proofs are in
Appendix~\ref{app:haar}.

\subsection{The coarse measure}

Apply Theorem~\ref{thm:AT} to $\mub$ on $G^S$, with $\Omega_e=G$ and $\lambda_e$ Haar measure for $e\in S$. The
density of $\mub$ with respect to product Haar measure is
$\rho(s)=\bar Z^{-1}\prod_Bw^{*n_B}(W_{\partial B}(s))$. It is continuous, it has integral $1$, and by
Lemma~\ref{lem:doeblin} it takes values in
$\bar Z^{-1}[(1-\varepsilon_m)^{|\mathcal B|},(1+\varepsilon_m)^{|\mathcal B|}]$. So $\rho$ is bounded above and below by positive constants, which may depend on $L$;
Theorem~\ref{thm:AT} uses them only qualitatively. Let $\psi_B:=\log w^{*n_B}$. Since $n_B\ge m^2$,
Lemma~\ref{lem:doeblin} gives $\osc\psi_B\le o$.

\begin{lemma}[coefficients of $\mub$]\label{lem:coef}
For $\mub$ on $G^S$, $\gamma+\kappa\le\Gamma(m)\le\frac12$.
\end{lemma}

\begin{proof}
The conditional density of $s_k$ given the other coarse edges is
\[
  \pi_k(z\mid\cdot)\propto\exp\Big(\sum_{B:\,k\in\partial B}\psi_B\big(W_{\partial B}(z,\cdot)\big)\Big).
\]
Suppose $i$ and $k$ lie on no common perimeter, or one of them is a spike. Then $\pi_k$ does not depend on $s_i$.
Hence $\varphi_{ik}\equiv1$, $\alpha_{ik}=1$ and $\delta_{ik}=0$.

Otherwise $i,k$ are perimeter edges with $c_{ik}\in\{1,2\}$ common blocks (Lemma~\ref{lem:geom}(iii)). Fix the
other variables and let $h_{x_i}(z):=\sum_{B:\,k\in\partial B}\psi_B(W_{\partial B}(x_i,z,\cdot))$. Then
\[
  \varphi_{ik}(x_i,y_i,z,\cdot)=\frac{e^{\Delta(z)}}{\sigma(e^{\Delta})},\qquad
  \sigma(\dd z)\propto e^{h_{y_i}(z)}\dd z,
\]
\[
  \Delta:=h_{x_i}-h_{y_i}=\sum_{B:\,i,k\in\partial B}\big[\psi_B(\cdots x_i\cdots)-\psi_B(\cdots y_i\cdots)\big].
\]
Terms from blocks whose perimeter does not contain $i$ cancel. Each bracket lies in $[-o,o]$. So
$\Delta\in[-c_{ik}o,c_{ik}o]$, $\osc\Delta\le2c_{ik}o$, and $\sigma(e^\Delta)\ge e^{\inf\Delta}$. Hence
\[
  \alpha_{ik}\le e^{\osc\Delta}\le e^{2c_{ik}o}\le e^{4o},\qquad
  \delta_{ik}\le\frac{e^{\sup\Delta}-e^{\inf\Delta}}{e^{\inf\Delta}}\le e^{4o}-1 .
\]
By Lemma~\ref{lem:geom}(iii), each $i$ has fewer than $16m$ such partners $k$. Therefore
\[
  \gamma\le16m\big(e^{8o}-1\big),\qquad\kappa\le\tfrac14\cdot16m\cdot2\big(e^{4o}-1\big)e^{8o},
\]
and $\gamma+\kappa\le\Gamma(m)\le\frac12$ by the choice of $m$.
\end{proof}

\begin{proposition}[coarse LSI; replaces {\cite[(4.3)]{PS}}]\label{prop:coarse}
For $L\ge2m$ and every $g\in C^1(G^S)$,
\[
  \Ent_{\mub}(g^2)\le2\Cb\sum_{e\in S}\mub\big(|\nabla_eg|^2\big),\qquad\Cb=2e^{2o}C_G .
\]
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:AT} and Lemma~\ref{lem:coef},
$\Ent_{\mub}(g^2)\le2\sum_{e\in S}\mub[\Ent_{\mub_e}(g^2)]$. Here $\mub_e$ is the single-edge conditional law, with
density $\propto e^{h}$ with respect to Haar measure, where $h=\sum_{B:\,e\in\partial B}\psi_B(W_{\partial B})$. By
Lemma~\ref{lem:geom}(i), $\osc h\le2o$; for spikes, $h\equiv0$. Lemma~\ref{lem:tools}(i)--(ii) gives
$\Ent_{\mub_e}(g^2)\le2e^{2o}C_G\int|\nabla_eg|^2\dd\mub_e$ for every value of the other variables. Integrate against
$\mub$.
\end{proof}

\subsection{The block interiors}

\begin{lemma}[conditional LSI; {\cite[(5.3)--(5.5)]{PS}} for general $G$]\label{lem:cond}
Let $K_0=e^{4m^2O_w}C_G$. For every $s$:
\begin{itemize}
\item $\Ent_{\nu_s}(F^2)\le2K_0\,\nu_s\big(\sum_{i\in I}|\nabla_iF|^2\big)$;
\item for every set $R$ of at most two blocks, with $I_R=\bigcup_{B\in R}I_B$, the measure
  $\nu_{R,s}:=\bigotimes_{B\in R}\nu_{B,s}$ satisfies
  $\Var_{\nu_{R,s}}(F)\le K_0\,\nu_{R,s}\big(\sum_{i\in I_R}|\nabla_iF|^2\big)$.
\end{itemize}
\end{lemma}

\begin{proof}
$\nu_{B,s}=Z^{-1}e^{V_B}\,\dd x_B$ with $V_B=\sum_{p\subset B}\log w(U_p)$. So
$\osc_{x_B}V_B\le n_BO_w<4m^2O_w$. Apply Lemma~\ref{lem:tools}(i)--(ii) to each block, then (iv) over blocks, then
(iii).
\end{proof}

\subsection{The gradient estimate}

For $F\in C^1(G^{E_L})$ and $\eta>0$, let $Q_\eta(s):=(\nu_s(F^2)+\eta)^{1/2}$. Write
$\nu_s(F^2)=\int F^2e^H\dd x/\int e^H\dd x$, with $H=\sum_{p\in P_L}\log w(U_p)$. Since $w>0$ is $C^1$ and $G^I$ is
compact, $\nu_s(F^2)$ and $Q_\eta$ are $C^1$ in $s$.

\begin{lemma}[{\cite[Lemma~6.1]{PS}} for general $G$]\label{lem:grad}
For $L\ge2m$,
\[
  \sum_{e\in S}|\nabla_eQ_\eta|^2\le2\sum_{e\in S}\nu_s\big(|\nabla_eF|^2\big)+128\,m^2K_0\,g_w^2\sum_{i\in I}\nu_s\big(|\nabla_iF|^2\big).
\]
\end{lemma}

\begin{proof}
Fix $e\in S$ and a unit vector $X\in\g$, and let $X_e$ be the derivative of $U_e$ in direction $X$. Differentiating
under the integral sign,
\[
  X_e\,\nu_s(F^2)=\nu_s(X_eF^2)+\Cov_{\nu_s}(F^2,X_eH).
\]
Let $R=R(e)$. The function $X_eH$ depends on $x$ only through $x_R$, and $\nu_s=\nu_{R^c,s}\otimes\nu_{R,s}$
\cite[(6.6)]{PS}. Hence $\Cov_{\nu_s}(F^2,X_eH)=\nu_{R^c,s}[\Cov_{\nu_{R,s}}(F^2,X_eH)]$. With
$\bar F:=\nu_{R,s}(F)$,
\[
  \Cov_{\nu_{R,s}}(F^2,X_eH)=\nu_{R,s}\big((F-\bar F)(F+\bar F)(X_eH-\nu_{R,s}X_eH)\big).
\]
Since $\nu_{R,s}((F+\bar F)^2)\le4\nu_{R,s}(F^2)$, the Cauchy--Schwarz inequality gives
\[
  |\Cov_{\nu_{R,s}}(F^2,X_eH)|\le4\|X_eH\|_\infty\Var_{\nu_{R,s}}(F)^{1/2}\nu_{R,s}(F^2)^{1/2}.
\]

\emph{Bound on $X_eH$.} If $U_p=V_1U_eV_2$, then
\[
  \frac{\dd}{\dd t}\log w\big(V_1U_ee^{tX}V_2\big)\Big|_{t=0}=\big\langle\nabla\log w(U_p),\Ad_{V_2^{-1}}X\big\rangle,
\]
and $|\Ad_{V_2^{-1}}X|=1$. The case where $U_e^{-1}$ appears in $U_p$ is the same. The edge $e$ lies in exactly two
plaquettes, so $\|X_eH\|_\infty\le2g_w$.

\emph{Combining.} Lemma~\ref{lem:cond} gives $\Var_{\nu_{R,s}}(F)\le K_0\nu_{R,s}(|\nabla_{I_R}F|^2)$. Use
$|X_eF|\le|\nabla_eF|$ and Cauchy--Schwarz in $\nu_{R^c,s}$, then take the supremum over unit $X$:
\[
  |\nabla_e\nu_s(F^2)|\le2\nu_s(F^2)^{1/2}\nu_s(|\nabla_eF|^2)^{1/2}+8g_w\sqrt{K_0}\,\nu_s(F^2)^{1/2}\nu_s(|\nabla_{I_{R(e)}}F|^2)^{1/2}.
\]
Divide by $2(\nu_s(F^2)+\eta)^{1/2}$, square, and use $(u+v)^2\le2u^2+2v^2$:
\[
  |\nabla_eQ_\eta|^2\le2\nu_s(|\nabla_eF|^2)+32K_0g_w^2\,\nu_s(|\nabla_{I_{R(e)}}F|^2).
\]
Sum over $e\in S$. By Lemma~\ref{lem:geom}(ii),(iv),
$\sum_{e\in S}|\nabla_{I_{R(e)}}F|^2=\sum_{i\in I}N_i|\nabla_iF|^2$ with $N_i\le4m^2$.\footnote{Piazza and Shen
write $n+1$ for this count \cite[p.~10]{PS}. For $m\times m$ blocks the number of $e\in S$ whose blocks contain a
given $i\in I_B$ is $|S_B|=(m+1)^2$. This changes only the unspecified absolute constant in their Lemma~6.1.}
\end{proof}

\subsection{Assembly}

\emph{Case $L<2m$.} No blocking is needed. $\mu_L=Z^{-1}e^V\dd U^{\otimes E_L}$ with $V=\sum_p\log w(U_p)$, and
$\osc V\le L^2O_w<4m^2O_w$. Lemma~\ref{lem:tools}(i)--(ii) gives~\eqref{eq:LSI} with constant $K_0\le C$.

\emph{Case $L\ge2m$.} By the chain rule for entropy \cite[(6.1)]{PS},
\[
  \Ent_{\mu_L}(F^2)=\mub\big(\Ent_{\nu_s}(F^2)\big)+\Ent_{\mub}\big(\nu_s(F^2)\big).
\]
By Lemma~\ref{lem:cond}, the first term is at most $2K_0\sum_{i\in I}\mu_L(|\nabla_iF|^2)$. For the second term,
apply Proposition~\ref{prop:coarse} to $g=Q_\eta$, then Lemma~\ref{lem:grad}, and use $\mub(\nu_s(\cdot))=\mu_L(\cdot)$:
\[
  \Ent_{\mub}\big(\nu_s(F^2)+\eta\big)\le2\Cb\Big[2\sum_{e\in S}\mu_L(|\nabla_eF|^2)+128\,m^2K_0g_w^2\sum_{i\in I}\mu_L(|\nabla_iF|^2)\Big].
\]
Let $\eta\downarrow0$ by bounded convergence. Adding the two terms,
\[
  \Ent_{\mu_L}(F^2)\le2\cdot2\Cb\sum_{e\in S}\mu_L(|\nabla_eF|^2)+2K_0\big(1+128\,m^2\Cb g_w^2\big)\sum_{i\in I}\mu_L(|\nabla_iF|^2)
  \le2C\sum_{e\in E_L}\mu_L(|\nabla_eF|^2).
\]
If $w\equiv1$, $\mu_L$ is product Haar measure and Lemma~\ref{lem:tools}(i) gives the claim with $C=C_G$. This proves
Theorem~\ref{thm:main}, given Theorem~\ref{thm:AT}.\qed

\section{Proof of Theorem~\ref{thm:AT}}\label{sec:AT}

We follow \cite[\S3]{CMT}, replacing sums over points by integrals against conditional densities. The heat-bath
semigroup scheme (Caputo, Menz and Tetali's adaptation of Marton's Langevin argument; see \cite[p.~4]{CMT}), the
logarithmic-mean estimate, the main cancellation and the covariance lemma are theirs. The only change is in Step~5,
in the main cancellation and the covariance term, where we avoid a supremum over an uncountable family.

\paragraph{Notation and basic facts.}
Write $x=(x_i,x_k,\xb_{ik})$, and let $D_ih(x;y_i):=h(y_i,\xb_i)-h(x)$ (a finite difference, not a gradient). We have $c_-\le\hat\rho_k\le c_+$ and
$c_-/c_+\le\pi_k\le c_+/c_-$. Moreover
\[
  \mu(\dd x)=\hat\rho_k(\xb_k)\,\bar\lambda_k(\dd\xb_k)\,\pi_k(x_k\mid\xb_k)\,\lambda_k(\dd x_k),
  \qquad\bar\lambda_k:=\textstyle\bigotimes_{j\ne k}\lambda_j .
\]
So $\mu_k[f]$ is a version of $\mu[f\mid\xb_k]$ that is defined at every point. For bounded measurable $g,h$,
\begin{equation}\label{eq:sym}
  \mu[\mu_kg]=\mu[g],\qquad\mu[g\,\mu_kh]=\mu[\mu_kg\,\mu_kh].
\end{equation}
Also $\alpha_{ik}\ge1$. Indeed, for fixed $(x_i,y_i,\xb_{ik})$ the densities $\pi_k(\cdot\mid x_i,\xb_{ik})$ and
$\pi_k(\cdot\mid y_i,\xb_{ik})$ both integrate to $1$ and are positive, so their ratio cannot be below $1$ everywhere.

\paragraph{Step 0: reduction to $\varepsilon\le f\le M$.}
Suppose \eqref{eq:AT} holds for every measurable $f$ with $\varepsilon\le f\le M$ for some constants
$0<\varepsilon\le M$. Given a measurable $f$ with $0\le f\le M$, apply it to $f+\varepsilon$ and let
$\varepsilon\downarrow0$. Since $u\mapsto u\log u$ is uniformly
continuous on $[0,M+1]$, both sides converge by bounded convergence. From now on $\varepsilon\le f\le M$.

\paragraph{Step 1: heat-bath semigroup.}
Let $\mathcal L:=\sum_k(\mu_k-I)$. On bounded measurable functions this is a bounded operator, with
$\|\mathcal L\|\le2N$. The semigroup $P_t:=e^{t\mathcal L}=e^{-Nt}\sum_{j\ge0}t^j(\sum_k\mu_k)^j/j!$ is
positivity preserving and satisfies $P_t1=1$. Hence $f_t:=P_tf\in[\varepsilon,M]$, and $t\mapsto f_t$ is $C^1$ in sup
norm with derivative $\mathcal Lf_t$. By~\eqref{eq:sym}, $\mu[\mathcal Lh]=0$ and
\[
  \cE(f,g):=-\mu[g\,\mathcal Lf]=\sum_k\mu\big[\Cov_{\mu_k}(f,g)\big]
  =\frac12\sum_i\int\mu(\dd x)\int\pi_i(y_i\mid\xb_i)\,\lambda_i(\dd y_i)\,D_if(x;y_i)\,D_ig(x;y_i).
\]

\paragraph{Step 2: ergodicity.}
We use the variational formula $\Ent_\nu(h)=\inf_{u>0}\nu[h\log h-h\log u-h+u]$, whose integrand is nonnegative, and
tensorization of entropy for product measures \cite[Prop.~2.2]{Led99}:
\begin{itemize}
\item $\Ent_\mu(f)\le c_+\Ent_\lambda(f)$;
\item $\Ent_\lambda(f)\le\sum_k\lambda[\Ent_{\lambda_k}(f)]$;
\item $\Ent_{\lambda_k}(f)\le(c_+/c_-)\Ent_{\mu_k}(f)$ pointwise;
\item $\lambda[h]\le c_-^{-1}\mu[h]$ for $h\ge0$.
\end{itemize}
Together these give $\Ent_\mu(f)\le C_0\sum_k\mu[\Ent_{\mu_k}(f)]$ with $C_0:=(c_+/c_-)^2$, as in
\cite[Lemma~2.2]{CMT}.

By Jensen's inequality, $\Ent_{\mu_k}(f)\le\Cov_{\mu_k}(f,\log f)$: the difference is
$\mu_kf\,(\log\mu_kf-\mu_k\log f)\ge0$. So $\Ent_\mu(f)\le C_0\,\cE(f,\log f)$. Since $u\log u$ is $C^1$ on
$[\varepsilon,M]$ and $\mu[\mathcal Lh]=0$,
\[
  \frac{\dd}{\dd t}\Ent_\mu(f_t)=\mu[(\log f_t+1)\mathcal Lf_t]=-\cE(f_t,\log f_t)\le-\frac{\Ent_\mu(f_t)}{C_0}.
\]
Hence $\Ent_\mu(f_t)\le e^{-t/C_0}\Ent_\mu(f)\to0$. This is the ergodicity hypothesis~\cite[(2.3)]{CMT}. The constant
$C_0$ depends on $c_\pm$, and hence possibly on $N$, but it is used only to obtain this limit.

\paragraph{Step 3: reduction to a Dirichlet-form inequality \textup{(\cite[Lemma~3.1]{CMT})}.}
Let $\Phi_k(t):=\mu[\Ent_{\mu_k}(f_t)]=\mu[f_t\log f_t]-\mu[\mu_kf_t\log\mu_kf_t]$. Since $\log\mu_kf_t$ is a function
of $\xb_k$ alone, \eqref{eq:sym} gives $\mu[\log(\mu_kf_t)\,\mu_k(\mathcal Lf_t)]=\mu[\log(\mu_kf_t)\,\mathcal Lf_t]$.
Hence
\[
  \Phi_k'(t)=\mu[\log f_t\cdot\mathcal Lf_t]-\mu[\log(\mu_kf_t)\cdot\mathcal Lf_t]=-\cE\big(f_t,\log(f_t/\mu_kf_t)\big).
\]
Moreover $0\le\Phi_k(t)=\Ent_\mu(f_t)-\Ent_\mu(\mu_kf_t)\le\Ent_\mu(f_t)\to0$. Integrating over $[0,T]$ and letting
$T\to\infty$,
\[
  \sum_k\mu[\Ent_{\mu_k}(f)]=\int_0^\infty\sum_k\cE\big(f_t,\log(f_t/\mu_kf_t)\big)\dd t,\qquad
  \Ent_\mu(f)=\int_0^\infty\cE(f_t,\log f_t)\,\dd t.
\]
So it suffices to prove, for every measurable $f$ with $\varepsilon\le f\le M$,
\begin{equation}\label{eq:star}
  \sum_k\cE\big(f,\log(f/\mu_kf)\big)\ge(1-\gamma-\kappa)\,\cE(f,\log f).
\end{equation}

\paragraph{Step 4: decomposition and the pointwise bound \textup{(\cite[(3.6), Prop.~3.2]{CMT})}.}
Let $\cE_i:=\int\mu(\dd x)\int\pi_i(y_i\mid\xb_i)\lambda_i(\dd y_i)\,D_if\,D_i\log f\ge0$, so that
$2\cE(f,\log f)=\sum_i\cE_i$. Since $\mu_kf$ does not depend on $x_k$, $D_k\log\mu_kf\equiv0$, and
\begin{equation}\label{eq:decomp}
  \sum_k2\cE\big(f,\log(f/\mu_kf)\big)=N\sum_i\cE_i-\sum_{k\ne i}T_{ki},
\end{equation}
where
\[
  T_{ki}:=\int\mu(\dd x)\int\pi_i(y_i\mid\xb_i)\lambda_i(\dd y_i)\,D_if(x;y_i)\,D_i\log\mu_kf(x;y_i).
\]

Fix $k\ne i$, $\xb:=\xb_{ik}$, $x_i$ and $y_i$. On $\Omega_k$ define:
\begin{itemize}
\item $F_x(z):=f(x_i,z,\xb)$ and $F_y(z):=f(y_i,z,\xb)$;
\item $\pi^x(z):=\pi_k(z\mid x_i,\xb)$ and $\pi^y(z):=\pi_k(z\mid y_i,\xb)$;
\item $\varphi:=\pi^x/\pi^y=\varphi_{ik}(x_i,y_i,\cdot,\xb)$.
\end{itemize}
Let $\Lambda(a,b):=(a-b)/(\log a-\log b)=\int_0^1a^{1-r}b^r\,\dd r$ be the logarithmic mean. It is jointly concave,
nondecreasing in each argument, and positively $1$-homogeneous. Let
\[
  \bar\nu:=\int\Lambda(F_y,F_x)\,\pi^x\,\dd\lambda_k>0,\qquad
  \nu(\dd z):=\frac{\Lambda(F_y(z),F_x(z))\,\pi^x(z)\,\lambda_k(\dd z)}{\bar\nu},
\]
and $a(z):=|\log F_y(z)-\log F_x(z)|$.
Then $\nu$ is a probability measure, and neither $\nu$ nor $\bar\nu$ depends on $x_k$. Pointwise, as densities with
respect to $\lambda_k$, we have the identity \cite[(3.15)]{CMT}
\begin{equation}\label{eq:315}
  \pi^x(z)\,|F_y(z)-F_x(z)|=\bar\nu\,\nu(z)\,a(z).
\end{equation}
Now $D_i\log\mu_kf(x;y_i)=\log\int F_y\pi^y-\log\int F_x\pi^x$. We use two facts.
\begin{itemize}
\item[(a)] $\int F_y(\pi^y-\pi^x)=-\Cov_{\pi^y}(F_y,\varphi)$, because $\int\varphi\,\pi^y=1$.
\item[(b)] We have $\pi^x\le\alpha_{ik}\pi^y$ and $\pi^y\le\alpha_{ik}\pi^x$, so
  $\int F_y\pi^x\le\alpha_{ik}\int F_y\pi^y$ and $\int F_y\pi^y\le\alpha_{ik}\int F_y\pi^x$.
  Jensen's inequality for the concave $\Lambda$ gives
  $\Lambda(\int F_y\pi^x,\int F_x\pi^x)\ge\bar\nu$. By monotonicity and homogeneity,
  $\Lambda(\int F_y\pi^y,\int F_x\pi^x)\ge\bar\nu/\alpha_{ik}$ and
  $\Lambda(\int F_y\pi^y,\int F_y\pi^x)\ge\alpha_{ik}^{-1}\int F_y\pi^y$.
\end{itemize}
Write $P:=\int F_y\pi^y$ and $c:=|\Cov_{\pi^y}(F_y,\varphi)|$. These give two bounds.
\begin{enumerate}
\item Pass through $\log\int F_y\pi^x$ and divide each difference by the corresponding logarithmic mean. This gives
  $|D_i\log\mu_kf|\le\int a\,\dd\nu+\alpha_{ik}c/P$.
\item Directly, $\int F_y\pi^y-\int F_x\pi^x=-\Cov_{\pi^y}(F_y,\varphi)+\int(F_y-F_x)\pi^x$, and
  $\int|F_y-F_x|\pi^x=\bar\nu\int a\,\dd\nu$. This gives
  $|D_i\log\mu_kf|\le\alpha_{ik}\int a\,\dd\nu+\alpha_{ik}c/\bar\nu$.
\end{enumerate}
Since $\alpha_{ik}\ge1$ and $\min(u,v)\le\sqrt{uv}$,
\begin{equation}\label{eq:A1}
  |D_i\log\mu_kf(x;y_i)|\le\alpha_{ik}\int a\,\dd\nu+\frac{\alpha_{ik}\,c}{(\bar\nu P)^{1/2}}.
\end{equation}
Accordingly, $|T_{ki}|\le A_{ki}+B_{ki}$, where $A_{ki}$ and $B_{ki}$ are the integrals of $|D_if|$ against the
two terms of~\eqref{eq:A1}.

\paragraph{Step 5: the main cancellation and the covariance term \textup{(\cite[\S\S3.2--3.3]{CMT})}.}
Recall that $\hat\rho_k(x_i,\xb)=\int\rho(x_i,u,\xb)\lambda_k(\dd u)$ is the density of $\xb_k=(x_i,\xb)$. Then
\begin{equation}\label{eq:disint}
  \mu(\dd x)\,\pi_i(y_i\mid\xb_i)\,\lambda_i(\dd y_i)
  =\hat\rho_k(x_i,\xb)\,\lambda_i(\dd x_i)\,\bar\lambda(\dd\xb)\cdot\pi^x(x_k)\,\pi_i(y_i\mid x_k,\xb)\,\lambda_k(\dd x_k)\,\lambda_i(\dd y_i),
\end{equation}
where $\bar\lambda=\bigotimes_{j\ne i,k}\lambda_j$. The symmetrization rests on the pointwise bound
\begin{equation}\label{eq:A2}
  \pi_i(y_i\mid x_k,\xb)\le\alpha_{ki}\,\pi_i(y_i\mid z,\xb)\qquad\text{for all }x_k,z\in\Omega_k,
\end{equation}
which holds because the ratio equals $\varphi_{ki}(x_k,z,y_i,\xb)$.

\emph{Term $A$.} By~\eqref{eq:315},
\[
  \int\lambda_k(\dd x_k)\,\pi^x(x_k)\,\pi_i(y_i\mid x_k,\xb)\,|D_if|\int a\,\dd\nu
  =\bar\nu\iint\nu(\dd x_k)\,\nu(\dd z)\,\pi_i(y_i\mid x_k,\xb)\,a(x_k)\,a(z).
\]
Use $a(x_k)a(z)\le\frac12a(x_k)^2+\frac12a(z)^2$. On the $a(z)^2$ half, apply~\eqref{eq:A2} and integrate out $x_k$.
Since $\alpha_{ki}\ge1$, the double integral is at most $\alpha_{ki}\int\nu(\dd z)\,\pi_i(y_i\mid z,\xb)\,a(z)^2$. By
\eqref{eq:315} again, $\bar\nu\,\nu(z)\,a(z)^2=\pi^x(z)\,D_if\,D_i\log f$ at $(x_i,z,\xb)$. Integrating
over the remaining variables with~\eqref{eq:disint},
\begin{equation}\label{eq:Aki}
  A_{ki}\le\alpha_{ik}\alpha_{ki}\,\cE_i\qquad\text{(\cite[(3.16)]{CMT})}.
\end{equation}
At this point Caputo, Menz and Tetali bound $\pi_i(y_i\mid x_k,\xb)$ by its supremum over $x_k$ (in the displays
before \cite[(3.16)]{CMT}); the symmetrization above uses only~\eqref{eq:A2}.

\emph{Covariance lemma \textup{(\cite[Lemma~3.3]{CMT})}.} Let $\pi$ be a probability measure, $g\ge\varepsilon$ and
$\psi$ bounded. Then
\[
  |\Cov_\pi(g,\psi)|\le\tfrac12\osc\psi\,\Big(\int g\,\dd\pi\Big)^{1/2}
  \Big(\iint\big(g(z')-g(z)\big)\big(\log g(z')-\log g(z)\big)\pi(\dd z)\pi(\dd z')\Big)^{1/2}.
\]
Indeed:
\begin{itemize}
\item $\Cov_\pi(g,\psi)=\frac12\iint(g'-g)(\psi'-\psi)$, so $|\Cov_\pi(g,\psi)|\le\frac12\osc\psi\iint|g'-g|$.
\item By Cauchy--Schwarz with weight $g+g'$, $\iint|g'-g|\le(2\int g)^{1/2}(\iint(g'-g)^2/(g+g'))^{1/2}$.
\item $\Lambda(a,b)\le\frac{a+b}2$ gives $(a-b)^2/(a+b)\le\frac12(a-b)(\log a-\log b)$.
\end{itemize}

\emph{Term $B$.} Apply the covariance lemma with $\pi=\pi^y$, $g=F_y$ and $\psi=\varphi$. Note $\osc\varphi\le\delta_{ik}$.
Write $\cJ(y_i,\xb)$ for the double integral; it depends on neither $x_i$ nor $x_k$. Then
$\alpha_{ik}c/(\bar\nu P)^{1/2}\le\frac12\alpha_{ik}\delta_{ik}\,\bar\nu^{-1/2}\cJ^{1/2}$. With~\eqref{eq:315} and
\eqref{eq:disint},
\[
  B_{ki}\le\tfrac12\alpha_{ik}\delta_{ik}\int\hat\rho_k(x_i,\xb)\,\lambda_i(\dd x_i)\,\bar\lambda(\dd\xb)\,\lambda_i(\dd y_i)\,
  \bar\nu^{1/2}\cJ^{1/2}\int\nu(\dd x_k)\,\pi_i(y_i\mid x_k,\xb)\,a(x_k).
\]
Use $\bar\nu^{1/2}a\,\cJ^{1/2}\le\frac12(\bar\nu a^2+\cJ)$ pointwise. This splits the bound into two parts.
\begin{itemize}
\item By~\eqref{eq:315}, the $\bar\nu a^2$ part equals $\frac14\alpha_{ik}\delta_{ik}\cE_i$.
\item For the $\cJ$ part, average~\eqref{eq:A2} over $z$ against the conditional density
  $q(z\mid\xb):=\hat\rho_i(z,\xb)/\hat\rho_{ik}(\xb)$ of $x_k$ given $\xb$. Here
  $\hat\rho_i(z,\xb):=\int\rho(u,z,\xb)\lambda_i(\dd u)$ and
  $\hat\rho_{ik}(\xb):=\iint\rho(u,z,\xb)\lambda_i(\dd u)\lambda_k(\dd z)$.
  Since $\int q(z\mid\xb)\,\pi_i(y_i\mid z,\xb)\,\lambda_k(\dd z)=\hat\rho_k(y_i,\xb)/\hat\rho_{ik}(\xb)$,
  \[
    \pi_i(y_i\mid x_k,\xb)\le\alpha_{ki}\,\frac{\hat\rho_k(y_i,\xb)}{\hat\rho_{ik}(\xb)}\qquad\text{for all }x_k .
  \]
  Since $\int\hat\rho_k(x_i,\xb)\lambda_i(\dd x_i)=\hat\rho_{ik}(\xb)$, the $\cJ$ part is at most
  \[
    \tfrac14\alpha_{ik}\alpha_{ki}\delta_{ik}\int\hat\rho_k(y_i,\xb)\,\cJ(y_i,\xb)\,\lambda_i(\dd y_i)\,\bar\lambda(\dd\xb).
  \]
\item Disintegrating $\cE_k$ over $(x_i,\xb)$ in the same way shows that this last integral equals $\cE_k$.
\end{itemize}
This replaces \cite[(3.18)--(3.21)]{CMT}, without the supremum. Since $\alpha_{ki}\ge1$,
\begin{equation}\label{eq:Bki}
  B_{ki}\le\tfrac14\alpha_{ik}\alpha_{ki}\delta_{ik}\,(\cE_i+\cE_k).
\end{equation}

\paragraph{Step 6: conclusion.}
Sum~\eqref{eq:Aki} and~\eqref{eq:Bki} over ordered pairs $k\ne i$, and in the $\cE_k$ part of~\eqref{eq:Bki} swap
the names $i\leftrightarrow k$:
\[
  \sum_{k\ne i}|T_{ki}|\le\sum_i\cE_i\Big[\sum_{k\ne i}\alpha_{ik}\alpha_{ki}+\tfrac14\sum_{k\ne i}(\delta_{ik}+\delta_{ki})\alpha_{ik}\alpha_{ki}\Big]
  \le\sum_i\cE_i\Big[\sum_{k\ne i}\alpha_{ik}\alpha_{ki}+\kappa\Big].
\]
With~\eqref{eq:decomp} and $N-\sum_{k\ne i}\alpha_{ik}\alpha_{ki}=1-\sum_{k\ne i}(\alpha_{ik}\alpha_{ki}-1)\ge1-\gamma$,
\[
  \sum_k2\cE\big(f,\log(f/\mu_kf)\big)\ge\sum_i\cE_i\,(1-\gamma-\kappa)=(1-\gamma-\kappa)\,2\cE(f,\log f),
\]
which is~\eqref{eq:star}. Every object above is an integral of a bounded measurable function. The coefficients
$\alpha$ and $\delta$ enter only through inequalities that hold at every point, so no measurable selection is
needed.\qed

\appendix
\section{Proofs of the block lemmas}\label{app:blocks}

\begin{proof}[Proof of Lemma~\ref{lem:doeblin}]
Write $w=w_-+(1-w_-)v$. For a probability density $h$, $h*1=\int h=1$. Hence
\[
  w^{*k}=w^{*(k-1)}*w=w_-+(1-w_-)\,w^{*(k-1)}*v,\qquad\text{so}\qquad
  w^{*k}-1=(1-w_-)\big(w^{*(k-1)}-1\big)*v,
\]
using $1*v=1$. Induction gives the identity. The sup bound follows from $\|h*v^{*(k-1)}\|_\infty\le\|h\|_\infty$. The
lower bound $w^{*k}\ge w_-$ follows from the first display. If $n\ge m^2$ and $\varepsilon_m<1$, then
$\|w^{*n}-1\|_\infty\le\varepsilon_m$, so $\osc\log w^{*n}\le\log\frac{1+\varepsilon_m}{1-\varepsilon_m}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:conv}]
Order the edges of $T_B$ as $t_1,\dots,t_{n-1}$, with $n=n_B$, and let $u_j\in I_B$ be the edge crossed by $t_j$.
After integrating $u_1,\dots,u_j$, group the plaquettes of $B$ into the $n-j$ components $R$ of the forest
$\{t_1,\dots,t_j\}$. Glue the plaquettes of each component along the crossed edges; the result is a disc $P_R$,
because the gluing pattern is a tree. Let $\omega_R$ be the holonomy along the boundary walk of $P_R$, read
counterclockwise. It is defined up to cyclic rotation, and $w^{*k}(\omega_R)$ is well defined because $w^{*k}$ is a
class function. An edge of $R$ that is not glued is traversed once by this walk if only one of its two plaquettes
lies in $R$, and twice, in opposite directions, if both do (a \emph{slit}).

We claim the integrand after $j$ integrations is $\prod_Rw^{*|R|}(\omega_R)$. For $j=0$ this is
$\prod_{p\subset B}w(U_p)$. Suppose the claim holds for $j$. The edge $u=u_{j+1}$ separates a plaquette of $R_1$ from
a plaquette of $R_2$, with $R_1\ne R_2$ because $T_B$ has no cycles. So $u$ is traversed exactly once by each of the
two boundary walks, in opposite directions, and by no other walk. Rotate the words to $\omega_{R_1}=U_uX$ and
$\omega_{R_2}=U_u^{-1}Y$; replace $U_u$ by $U_u^{-1}$ if needed, using inversion invariance of Haar measure. Here
$X,Y$ do not contain $U_u$. Substituting $V=U_uX$ and using that $w^{*k_2}$ is a class function,
\[
\begin{aligned}
  \int w^{*k_1}(U_uX)\,w^{*k_2}(U_u^{-1}Y)\,\dd U_u&=\int w^{*k_1}(V)\,w^{*k_2}(XV^{-1}Y)\,\dd V\\
  &=\int w^{*k_1}(V)\,w^{*k_2}(V^{-1}YX)\,\dd V=w^{*(k_1+k_2)}(YX).
\end{aligned}
\]
The boundary walk of $P_{R_1\cup R_2}$ is $X$ followed by $Y$, and $XY$ is a cyclic rotation of $YX$. This proves the
claim for $j+1$.

After all $n-1$ integrations there is a single component, $B$ itself. Its boundary walk is the perimeter walk with,
at the top of each interior column line, a detour down the spike and back. The detour contributes a subword
$e_1\cdots e_{b-1}e_{b-1}^{-1}\cdots e_1^{-1}$, which is the identity in any group. So
$\omega_B=W_{\partial B}(s)$ up to rotation, and the integral equals $w^{*n}(W_{\partial B}(s))$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:geom}]
\emph{(i)} Since $q\ge2$, each direction has at least two intervals, each of length at most $2m-1<L$. So a block is
an embedded $a\times b$ rectangle, and opposite sides of its perimeter lie on distinct lattice lines. Consider a
perimeter edge on the right side of $B=I\times J$. It lies on the line between $I$ and the next interval $I'\ne I$,
so it is on the left side of $I'\times J\ne B$. Its two plaquettes lie in these two blocks, so it is an edge of no
other block. The other sides are handled in the same way.
\emph{(ii)} The two plaquettes containing $e$ lie in at most two blocks. Edges of $I_B$ and spikes of $B$ are interior
to $B$.
\emph{(iii)} A perimeter has $2(a+b)\le4(2m-1)$ edges. A perimeter edge lies on two perimeters, so it shares a
perimeter with at most $2(8m-5)<16m$ other edges, and with each of them it shares at most two perimeters. When
$L=2m$, two blocks can share two sides; the count still holds.
\emph{(iv)} An edge $e\in S$ has $B\in R(e)$ if and only if it is an edge of a plaquette of $B$, that is, $e\in S_B$.
Then $|S_B|=(a+1)(b+1)\le(2m)^2$.
\end{proof}

\section{Haar log-Sobolev inequality and perturbation lemmas}\label{app:haar}

\begin{lemma}\label{lem:haar}
For a bi-invariant metric on $G$, the sectional curvature of the plane spanned by orthonormal $X,Y\in\g$ is
$\frac14|[X,Y]|^2\ge0$, and \eqref{eq:Ric} holds. Consequently, Lemma~\ref{lem:tools}(i) holds with
$C_G=(1+2\pi)D_G^2/\pi^2$.
\end{lemma}

\begin{proof}
Identify left-invariant vector fields with elements of $\g$.
\begin{enumerate}
\item $\Ad$-invariance gives $\langle[X,Y],Z\rangle=-\langle Y,[X,Z]\rangle$.
\item Inner products of left-invariant fields are constant, so the Koszul formula reduces to
  \[
    2\langle\nabla_XY,Z\rangle=\langle[X,Y],Z\rangle-\langle[X,Z],Y\rangle-\langle[Y,Z],X\rangle=\langle[X,Y],Z\rangle,
  \]
  that is, $\nabla_XY=\frac12[X,Y]$.
\item The Jacobi identity then gives $R(X,Y)Z=-\frac14[[X,Y],Z]$.
\item Hence $\langle R(X,Y)Y,X\rangle=\frac14|[X,Y]|^2$, and summing over an orthonormal basis gives~\eqref{eq:Ric};
  see also \cite{Mil76}.
\end{enumerate}
So $G$ is a compact connected Riemannian manifold with $\Ric\ge0$ and diameter $D_G$, and $\dd U$ is its normalized
volume. By \cite[Theorem~7.3]{Led99}, the best constant $\rho_0$ in
$\rho_0\Ent(f^2)\le2\int|\nabla f|^2\dd U$ satisfies $\rho_0\ge\pi^2/((1+2\pi)D_G^2)$, that is, $1/\rho_0\le C_G$.
That theorem is stated for smooth $f$. It extends to $f\in C^1(G)$ by approximation in $C^1$ norm, since both sides
are continuous in that norm on a compact manifold. Tensorization of entropy \cite[Prop.~2.2]{Led99} then gives the
product statement.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tools}(ii)--(iv)]
\emph{(ii)} By the variational formula, $\Ent_{\tilde\nu}(f^2)\le\sup(\dd\tilde\nu/\dd\nu)\,\Ent_\nu(f^2)$.
Also $\nu(|\nabla f|^2)\le\sup(\dd\nu/\dd\tilde\nu)\,\tilde\nu(|\nabla f|^2)$. The product of the two suprema is
$e^{\sup V-\inf V}$. This is the argument of Holley and Stroock~\cite{HS87}. In \cite[p.~200]{Led99} it is stated
with the factor $e^{4K}$ for potentials that differ by at most $K$ in sup norm; the same lines give the factor
$e^{\osc V}$ used here.
\emph{(iii)} Apply the LSI to $1+\varepsilon f$ and let $\varepsilon\to0$ \cite[Prop.~2.1]{Led99}.
\emph{(iv)} Entropy tensorizes for product measures \cite[Prop.~2.2]{Led99}. Apply the LSI of each factor to the
function of that coordinate with the others fixed.
\end{proof}


\end{document}